\documentclass[11pt,reqno]{amsart}
\usepackage[T1]{fontenc}
\usepackage{lmodern,amsmath,amssymb}
\usepackage[expansion=false]{microtype}
\usepackage[a4paper,textwidth=150mm,textheight=241mm,headheight=14pt,headsep=6mm,centering]{geometry}
\usepackage[hidelinks,pdfpagelabels]{hyperref}
\hypersetup{pdftitle={Ackermann lower bounds for hypergraph removal},
  pdfauthor={Jianfeng Hou and Hongbin Zhao},
  pdfsubject={Extremal combinatorics}}
\allowdisplaybreaks[1]
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\newcommand{\eps}{\varepsilon}
\newcommand{\F}{\mathcal F}
\newcommand{\Z}{\mathbb Z}
\newcommand{\EE}{\mathbb E}
\newcommand{\supp}{\operatorname{supp}}
\newcommand{\D}{\mathcal D}
\newcommand{\ind}{\mathbf 1}
\newcommand{\Emb}{\operatorname{Emb}}
\newcommand{\Aut}{\operatorname{Aut}}
\newcommand{\ip}[2]{\langle #1,#2\rangle}
\newcommand{\hd}[1]{\par\smallskip\noindent\textbf{#1.}\enspace}
\newcommand{\hex}[1]{\url{https://hexagonmath.org/#1}}
\newcommand{\byname}[1]{\textsc{#1}}
\title[Ackermann lower bounds for hypergraph removal]{Ackermann lower bounds for hypergraph removal}
\author{Jianfeng Hou}
\author{Hongbin Zhao}
\address{Center for Discrete Mathematics, Fuzhou University, Fuzhou, Fujian, China}
\email[Jianfeng Hou]{jfhou@fzu.edu.cn}
\email[Hongbin Zhao]{hbzhao2024@163.com}
\date{}
\begin{document}
\begin{abstract}
The hypergraph removal lemma guarantees a positive density of simplices, depending only on $r$ and $\eps$, in any $n$-vertex $r$-uniform hypergraph from which at least $\eps n^r$ edges must be deleted to destroy all simplices. We show that the reciprocal of this density has no primitive recursive upper bound in $r$ and $\lceil1/\eps\rceil$, answering a question of Shapira. The required level of the Ackermann hierarchy is at least $r/12-O(1)$. For each $2\le h\le r$, we construct a fixed $r$-uniform hypergraph of intersection height $h$ for which the reciprocal of the guaranteed copy density is at least $A_h(c\log(1/\eps))$ for all sufficiently small $\eps>0$, where $A_h$ is the $h$th Ackermann function starting at $A_1(t)=2^t$ and $c>0$ is a constant. This matches our earlier upper bound up to a constant factor in the logarithmic argument. In particular, a $3$-uniform hypergraph on sixteen vertices already requires a wowzer bound. The proof iteratively shortens comparisons of long binary words. At each level we collect short words computed on small cliques and verify many conditions on them at once by passing to larger cliques.
\end{abstract}
\maketitle

\section{Introduction}

Let $F$ be a fixed simple $r$-uniform hypergraph, henceforth an $r$-graph, with at least one edge. Write $v(F)=|V(F)|$. A labelled copy of $F$ in an $n$-vertex $r$-graph $G$ is an injection $x:V(F)\to V(G)$ with $x(e)\in E(G)$ for every $e\in E(F)$. Write $\Emb(F,G)$ for the set of these copies and $\tau_F(G)$ for the minimum number of edges whose deletion makes $G$ $F$-free. For sufficiently small $\eps>0$, put
\[
 \delta_F(\eps)=\inf\bigl\{|\Emb(F,G)|/n^{v(F)}:
          |V(G)|=n,\ \tau_F(G)\ge\eps n^r,\ n\ge1\bigr\}.
\]
The hypergraph removal lemma states that $\delta_F(\eps)>0$. We study the growth of $\delta_F(\eps)^{-1}$ as $\eps$ tends to zero.

We use the notation of \cite{HZ}. For integers $j,t\ge1$, put $A_1(t)=2^t$, $A_{j+1}(1)=2$ and $A_{j+1}(t+1)=A_j(A_{j+1}(t))$. Thus $A_2$ is the tower function and $A_3$ is the wowzer function. Positive real arguments of $A_j$ are rounded up to integers. All logarithms are natural unless otherwise indicated.

For $F=K_{r+1}^{(r)}$, the $r$-uniform simplex, Shapira \cite[Problem~3.9]{Sh} asked whether one can bound $\delta_F(\eps)^{-1}$ by $A_j(1/\eps)$ with $j$ independent of $r$. Our first result shows that the required level grows at least linearly with $r$.

\begin{theorem}[Simplices]\label{thm:simplex}
Let $h\ge3$ be odd, $r+1\ge12(h+1)$ and $F=K_{r+1}^{(r)}$. For some $c=c(h,r)>0$ and all sufficiently small $\eps>0$,
\[
                    \delta_F(\eps)^{-1}\ge A_h(c\log(1/\eps)).
\]
The bound is witnessed by $r$-graphs of arbitrarily large order.
\end{theorem}

For $r\ge47$ take the largest odd integer $h\le (r+1)/12-1$. This gives a lower bound at level $r/12-O(1)$, compared with the upper bound at level $r$ in \cite{HZ}. In particular, a wowzer bound is necessary already for $K_{48}^{(47)}$. For $r\ge5$ Lemma~\ref{lem:transfer} and the four-clique result of Xie and Zhu \cite{XZ} also give a tower lower bound of height $\Omega_r(\log(1/\eps))$. For the tetrahedron $K_4^{(3)}$ these results leave open whether $\delta_{K_4^{(3)}}(\eps)^{-1}\le A_2((1/\eps)^C)$ for some constant $C$.

\begin{corollary}\label{cor:pr}
There is no primitive recursive function $g$ such that for every $r\ge2$ and $F=K_{r+1}^{(r)}$ one has $\delta_F(1/m)^{-1}\le g(r,m)$ for all sufficiently large integers $m$ depending on $r$. The same holds if one restricts the infimum to hosts of order at least $n_0(r,m)$, for any choice of $n_0$.
\end{corollary}

This rules out $g(r,m)=A_j(m)$ for every fixed $j$, answering Shapira's question. Dodos and Kanellopoulos \cite[Appendix~F.4, Problem~7]{DK} asked whether removal admits primitive recursive bounds in the order of the hypergraph, its uniformity and the reciprocal of the deletion parameter. Corollary~\ref{cor:pr} answers this part of their question already for hypergraphs on $r+1$ vertices. For each fixed $r$ the known bounds for the simplex are primitive recursive.

\hd{The intersection height}
For a nonempty finite family $\F$ of nonempty sets, put
\[
 \D(\F)=\Bigl\{\bigcap_{e\in\mathcal A}e:
                 \varnothing\ne\mathcal A\subseteq\F\Bigr\}\setminus\{\varnothing\},
 \qquad
 h(\F)=\max\{k:\exists\,S_1\subsetneq\cdots\subsetneq S_k\text{ in }\D(\F)\}.
\]
For an $r$-graph $F$ put $h(F)=h(E(F))$. We have $h(F)\le r$, with equality for the simplex, and $h(F)\le2$ for a linear $r$-graph. In \cite[Theorem~1.1]{HZ} we proved that $\delta_F(\eps)^{-1}\le A_{h(F)}(C_F\log(2/\eps))$ for a constant $C_F$. To allow equality in $\tau_F(G)\ge\eps n^r$, we apply that theorem with $\eps/2$ and use $\log(4/\eps)\le2\log(2/\eps)$, increasing $C_F$ if necessary. Our second result gives matching examples at each height from $2$ to $r$.

\begin{theorem}[Intersection height]\label{thm:main}
For each $2\le h\le r$ there are a fixed $r$-graph $F$ with $h(F)=h$ and a constant $c_F>0$ such that, for all sufficiently small $\eps>0$,
\[
                    \delta_F(\eps)^{-1}\ge A_h(c_F\log(1/\eps)).
\]
The bound is witnessed by $r$-graphs of arbitrarily large order. For $h=r$ one can take $v(F)=8\lceil(r+1)/2\rceil$.
\end{theorem}

For $h=r=3$, take eight disjoint pairs indexed by an eight-cycle. For every two consecutive or opposite pairs include the four triples on their union. For this $3$-graph on $16$ vertices with $48$ edges, the logarithmic argument of the wowzer bound is sharp up to a constant factor.

The height alone does not determine the bound for an individual $F$. The complete $r$-partite $r$-graph with two vertices per class has height $r$, as one sees by changing one coordinate of an edge at a time and intersecting successively. Yet it has a polynomial removal bound. Indeed, polynomial removal holds precisely for $r$-partite $r$-graphs, by Alon \cite{Alon} for graphs and Gishboliner and Shapira \cite{GS} for hypergraphs. A single edge gives sharpness at height one.

\hd{Background}
The triangle removal lemma arose in the work of Ruzsa and Szemer\'edi \cite{RSz} on triple systems. It gives a short route to Roth's theorem on three-term progressions \cite{Roth}. In the other direction, progression-free sets such as Behrend's \cite{Be} give graphs with many edge-disjoint triangles and no other triangles. The corresponding construction for simplices gives the bound $\delta_F(\eps)^{-1}\ge 2^{\Omega_r((\log(1/\eps))^2)}$ for $F=K_{r+1}^{(r)}$ and each fixed $r\ge2$ (see Kohayakawa, Nagle and R\"odl \cite{KNR} and \cite[Lemma~2.7]{GS}). It already rules out a polynomial bound, but the gap between this scale and a tower of height proportional to $\log(1/\eps)$ is large.

The graph removal lemma was stated for cliques by Alon, Duke, Lefmann, R\"odl and Yuster \cite{ADLRY} and for general graphs by F\"uredi \cite{Fu} (see \cite[\S1]{CF} for the history). Extending Szemer\'edi's regularity method \cite{Sz} to hypergraphs took considerably longer. Frankl and R\"odl \cite{FR} treated the tetrahedron. The general results of Gowers \cite{Go} and, independently, Nagle, R\"odl, Schacht and Skokan \cite{RSk,NRS,RSka} gave, among other applications, a combinatorial proof of the multidimensional Szemer\'edi theorem of Furstenberg and Katznelson \cite{FK}. The growth of the quantitative bounds comes from repeated refinement at successively lower uniformities. Tao \cite[Remark~2.11]{Tao} raised the possibility of avoiding these large bounds for removal. Conlon and Fox \cite[\S6.5]{CF} discussed the prospect of a primitive recursive bound, or even a tower bound.

For regular partitions themselves, Gowers \cite{Gow} proved a tower lower bound for graphs, sharpened by Fox and Lov\'asz \cite{FL}. Moshkovitz and Shapira \cite{MS} proved an Ackermann lower bound for hypergraph regularity and suggested in \cite[\S1.1]{MS} that a bound of the form $A_r(O_F(\log(1/\eps)))$ should hold for removal. A lower bound on the number of classes in a regular partition places no such restriction on an argument that counts copies directly. For graphs, Fox \cite{Fox} bypassed the regularity lemma and reduced the tower height to $O_F(\log(1/\eps))$. The proof in \cite{HZ} gives the corresponding logarithmic argument at height $h(F)$ in all uniformities.

Recent work shows how differently two graphs can behave at the same intersection height. Ma and Xie \cite{MX} obtained a double-exponential upper bound for the triangle. Wang \cite{Wang} introduced a recursive comparison of binary words for induced removal, expanded in \cite{Wang2}. Building on \cite{Wang}, O'Dowd \cite{OD} proved that the Wagner graph requires a tower of height $\Omega(\log(1/\eps))$. Xie and Zhu \cite{XZ} obtained matching tower heights for every graph of chromatic number at least four, as well as a double-exponential upper bound for graphs with two-degenerate core. In particular, the graph case of Theorem~\ref{thm:main} is known. For $r\ge3$ one can also obtain the height-two case from the result for $K_{r+1}$ by adjoining $r-2$ private vertices to each edge, as explained at the end of Section~\ref{sec:patterns}. We need a form of the graph construction in which one can repeat the reduction many times at bounded total cost.

\hd{Idea of the proof}
At each vertex of $F$ put a random label. Each edge $e$ carries a test depending only on the labels on $e$. Write $\mathcal A$ for the event that all tests pass. We construct a product law $U$ and a joint law $P$ for which $U(\mathcal A)$ is small, $P(\mathcal A)=1$ and $P_e\le BU_e$ on every edge. In a suitable partite host the first probability controls the number of labelled copies. The marginal bounds ensure that a copy sampled from $P$ uses any given host edge with small probability. This gives the deletion bound.

We first construct such tests on an auxiliary $h$-graph and then transfer them to $F$. Start with two words of length $A_h(t)$ at vertices that belong to no common edge. Under $U$ they are independent and uniform. In the initial planting we give both vertices the same uniform word. If the tests force equality, then $U(\mathcal A)\le 2^{-A_h(t)}$. The problem is to achieve this with $B=\exp(O(t))$.

A graph reduction replaces a comparison of $2^k$ bits by comparisons of length polynomial in $k$. It also produces a bounded number of short words, called colours, subject to a joint condition. Prescribing their values by conditioning can multiply $B$ by a constant. This is affordable for $O(t)$ reductions.

Consider now the first step from pairs to triples, with $h=3$. To shorten a comparison of length $A_2(k)$ in a single step we use $k$ graph reductions. A fixed factor $K>1$ per reduction would give a factor $K^k$ in this one step. We leave the colours unspecified and make the cost of a graph reduction with parameter $s$ at most $\exp(1/s)$. We choose the parameters so that the product of these costs is at most $\exp(1/k)$.

Concatenate the colours on each edge $uv$ into a word of length $O(k)$. In a four-clique $T$ containing $uv$, each $w\in T$ can read this word on $\{u,v,w\}$. Each reading uses at most three vertices and no triple contains all four readers. This allows us to check all the old conditions together, leaving only a bounded number of colours on sets of size at most three. The same argument with larger cliques gives the induction.

In Section~\ref{sec:patterns} we reduce both theorems to Proposition~\ref{prop:tests} by transferring local tests to the edges of the desired hypergraph. Section~\ref{sec:lift} proves the proposition by induction on the size of the tests, with the graph case proved in Section~\ref{sec:base}.

\clearpage
\section{From local tests to removal bounds}\label{sec:patterns}

Let $V$ be a finite set. For each $v\in V$ let $\Omega_v$ be a nonempty finite set and let $U_v$ be a probability law of full support on $\Omega_v$ with rational masses. Put $\Omega_S=\prod_{v\in S}\Omega_v$ for $S\subseteq V$, $\Omega=\Omega_V$ and $U=\bigotimes_{v\in V}U_v$. Write $X_S(x)=x_S$ for the projection onto $\Omega_S$, $X=X_V$ and $X_v=X_{\{v\}}$. We take $\Omega_\varnothing$ to be a singleton. For a law $\pi$ on $\Omega$ write $\pi_S$ for its marginal on $\Omega_S$. All inequalities between measures are pointwise.

A test on $S$ is a function $\Omega_S\to\{0,1\}$. We identify it with its pullback to $\Omega$ and say that it passes if its value is one. Write $\mathcal A$ for the event that all the tests under consideration pass. We call $U$ the reference law and a law $P$ with $P(\mathcal A)=1$ the planted law.

A hypergraph is a \emph{core} if every endomorphism is an automorphism. Here an endomorphism is a map of the vertex set into itself taking edges to edges.

\begin{lemma}\label{lem:realize}
Let $F$ be an $r$-graph on $V$ which is a core, and put $w=v(F)$. Suppose that we have one test on each edge of $F$, with $P(\mathcal A)=1$, $U(\mathcal A)=\rho$ and $P_e\le BU_e$ for all $e\in E(F)$. For every positive integer $M$ clearing the denominators of all the $U_v(a)$ there is an $r$-graph $G$ on $wM$ vertices with
\[
         \tau_F(G)\ge M^r/B,\qquad
         |\Emb(F,G)|=|\Aut(F)|M^w\rho.
\]
\end{lemma}

\begin{proof}
For each $v\in V$ form a part of size $M$ containing $MU_v(a)$ vertices of label $a$ for each $a\in\Omega_v$. Keep an $r$-set if its parts form an edge $e$ of $F$ and its labels pass the test on $e$. Composing any embedding with the part map gives an endomorphism of $F$, hence an automorphism. Thus every embedding uses all parts and its transversal passes every test. Conversely, composing a passing transversal with any automorphism gives an embedding. There are $M^w\rho$ such transversals, proving the count.

Draw $X$ according to $P$ and choose a representative uniformly and independently in each prescribed label class. These representatives give a copy almost surely. A given host edge with labels $a$ on parts $e$ is used with probability $P_e(a)/(M^rU_e(a))\le B/M^r$. The union bound gives $1\le\tau_F(G)B/M^r$.
\end{proof}

The next lemma places one test on each face of a simplex and preserves the marginal density ratio on that face.

\begin{lemma}\label{lem:transfer}
Let $m\ge2$ and let $S_1,\ldots,S_m\subseteq V$ be possibly repeated sets with $\bigcap_{i=1}^m S_i=\varnothing$. Suppose that tests on these sets satisfy $U(\mathcal A)=\rho$, $P(\mathcal A)=1$ and $P_{S_i}\le BU_{S_i}$ for every $i$. Then there are tests on $e_i=[m]\setminus\{i\}$ and laws $\widetilde U,\widetilde P$ with the same properties and the same $\rho,B$, where $\widetilde U$ is a product of uniform laws.
\end{lemma}

\begin{proof}
For $v\in V$ put $I_v=\{i:v\notin S_i\}\ne\varnothing$. By rationality choose a finite cyclic group $G_v$ and a map $\phi_v:G_v\to\Omega_v$ taking the uniform law to $U_v$. At vertex $i$ put a variable $Y_{v,i}\in G_v$ for every $v$ with $i\in I_v$. Write $Y_i=(Y_{v,i})_{v\notin S_i}$ and $Y_{e_i}=(Y_j)_{j\ne i}$. Under $\widetilde U$ all these variables are independent and uniform. Define
\[
 X_v=\phi_v\Bigl(\sum_{i\in I_v}Y_{v,i}\Bigr),\qquad
 \widetilde P(y)=\widetilde U(y)\frac{P(X(y))}{U(X(y))}.
\]
The sums are independent over $v$ and uniform since each $I_v$ is nonempty. Thus $\widetilde U(X=x)=U(x)>0$ and $\widetilde P(X=x)=\widetilde U(X=x)P(x)/U(x)=P(x)$. In particular $\widetilde P$ has total mass one. For $v\in S_i$ we have $i\notin I_v$, so $X_{S_i}$ is determined by $Y_{e_i}$. Applying the old test on $S_i$ to these labels preserves both probabilities of simultaneous acceptance.

Fix $Y_{e_i}=z$ and write $a$ for the resulting value of $X_{S_i}$. For each $v\notin S_i$ the sum defining $X_v$ still contains a uniform term $Y_{v,i}$, even if $I_v=\{i\}$. Under $\widetilde U$ these terms are mutually independent and independent of $Y_{e_i}$, so the conditional law of $X_{V\setminus S_i}$ is $U_{V\setminus S_i}$. Consequently
\[
 \frac{\widetilde P_{e_i}(z)}{\widetilde U_{e_i}(z)}
 =\EE_{\widetilde U}\left[\frac{P(X)}{U(X)}\,\middle|\,Y_{e_i}=z\right]
 =\frac{P_{S_i}(a)}{U_{S_i}(a)}\le B. \qedhere
\]
\end{proof}

\hd{The choice of the hypergraph}
Fix $2\le h\le r$. Let $W$ be the Wagner graph on $\Z/8\Z$ with differences $\pm1,4$. Replace each vertex $i$ by a clique $C_i$ of size $p=\lceil(r+1)/2\rceil$, joining $C_i$ and $C_j$ completely if and only if $ij\in E(W)$. Write $J$ for the resulting graph and $\F$ for its family of $h$-cliques. Since $W$ is triangle-free, every clique of $J$ lies in some $C_i\cup C_j$ with $ij\in E(W)$. Each such union is a clique of size $2p\ge r+1$.

For each $e\in\F$ take a set $D_e$ of $r-h$ new vertices, all these sets pairwise disjoint. Define $F$ by $E(F)=\{e\cup D_e:e\in\F\}$ on $V(J)\cup\bigcup_{e\in\F}D_e$. For $h=r$ we have $E(F)=\F$.

We claim that $h(F)=h$ and $F$ is a core.
Distinct edges meet in at most $h-1$ vertices, so $h(F)\le h$. In an $(h+1)$-clique $T=\{v_1,\ldots,v_{h+1}\}$ let $e_i=T\setminus\{v_i\}$. The intersections $\bigcap_{i=1}^s(e_i\cup D_{e_i})$, $1\le s\le h$, have sizes $r,h-1,\ldots,1$. Thus $h(F)=h$.

First let $\varphi$ be an endomorphism of $W$ and put $a_i=|\varphi^{-1}(i)|$. Each neighbourhood is an independent triple and $\alpha(W)=3$, since four independent vertices on the eight-cycle would include an opposite pair. The preimage of an independent set is independent, so $\sum_{j\in N_W(i)}a_j\le3$ for all $i$. Summing gives $3\sum_j a_j=24$, so equality holds throughout. The circulant adjacency matrix of $W$ has eigenvalues $2\cos(\pi j/4)+(-1)^j$, $0\le j<8$, all nonzero. Hence $a_i=1$ for every $i$.

Now let $\psi$ be an endomorphism of $J$. For $ij\in E(W)$ the image of $C_i\cup C_j$ is a $2p$-clique, hence another such union. If $\psi(C_i)$ meets two distinct classes $C_s$ and $C_t$, then $\psi(C_j)=(C_s\cup C_t)\setminus\psi(C_i)$ for every $j\in N_W(i)$. In particular $\psi(C_{i+1})=\psi(C_{i+4})$. Along the path $i+1,i+2,i+3,i+4$, consecutive images are disjoint and complete to each other. Since $\psi(C_{i+3})$ is complete to $\psi(C_{i+4})=\psi(C_{i+1})$, the first three images form a $3p$-clique, a contradiction. Thus $\psi$ maps classes onto classes and induces an automorphism of $W$.

Finally, the graph of pairs covered by edges of $F$ induces exactly $J$ on $V(J)$, since every edge of $J$ extends to an $h$-clique. Every vertex of $J$ lies in a clique of size $2p>r$, whereas each vertex of $D_e$ has degree $r-1$. Any endomorphism of $F$ therefore restricts to an automorphism $\psi$ of $J$. Since $e\cup D_e$ is the unique edge containing $e$, the map takes $D_e$ bijectively onto $D_{\psi(e)}$.

We now state the estimate on local tests used in both theorems.

\begin{proposition}[Local tests on cliques]\label{prop:tests}
Let $2\le h\le r$, let $J$ be the graph constructed above and let $\F$ be the family of its $h$-cliques. There are constants $C>0$ and $t_0\ge1$ depending only on $J$ and $h$ such that for every integer $t\ge t_0$ one can choose nonempty finite label sets $\Omega_v$ for $v\in V(J)$, a product law $U=\bigotimes_{v\in V(J)}U_v$ of full support with rational masses, a law $P$ on the same space and one test on each $e\in\F$. Writing $\mathcal A$ for the event that all tests pass, we have
\[
 P_e\le\exp(Ct)U_e\quad(e\in\F),\qquad P(\mathcal A)=1,\qquad U(\mathcal A)\le 2^{-A_h(t)}.
\]
\end{proposition}

We prove Proposition~\ref{prop:tests} in Sections~\ref{sec:lift} and~\ref{sec:base}.

\begin{proof}[Proof of Theorems~\ref{thm:simplex} and~\ref{thm:main}]
In each case we construct an $r$-uniform core $F$ and obtain from Proposition~\ref{prop:tests} tests on $E(F)$ with the same bounds.

For Theorem~\ref{thm:simplex}, use the construction above with $h$ in place of $r$, so $p=(h+1)/2<h$ as $h\ge3$ is odd. Each $h$-clique meets exactly two classes and each adjacent pair of classes gives $\binom{2p}{h}=h+1$ such cliques. Thus $|\F|=12(h+1)$. The total intersection is empty since $W$ has two disjoint edges. Repeat tests to reach $r+1\ge12(h+1)$, preserving the joint event and the marginal bounds. Lemma~\ref{lem:transfer} gives the required tests on $F=K_{r+1}^{(r)}$. This is a core since every pair of vertices lies in an edge.

For Theorem~\ref{thm:main}, take the $r$-graph $F$ constructed above with $p=\lceil(r+1)/2\rceil$. Give each private vertex a constant label and use the test on $e$ for $e\cup D_e$. This preserves the joint event and all marginal density ratios.

In both cases Lemma~\ref{lem:realize} with $w=v(F)$ and $B=\exp(Ct)$ gives arbitrarily large hosts on $n=wM$ vertices with
\[
 \frac{\tau_F(G)}{n^r}\ge w^{-r}\exp(-Ct),\qquad
 \frac{|\Emb(F,G)|}{n^w}\le\frac{|\Aut(F)|}{w^w}\,2^{-A_h(t)}
                           \le\frac1{A_h(t)}.
\]
Take $t=\lceil c\log(1/\eps)\rceil$ with $0<c<1/C$. Then $w^{-r}\exp(-Ct)\ge w^{-r}\exp(-C)\eps^{Cc}>\eps$ for sufficiently small $\eps$.
\end{proof}

\begin{proof}[Proof of Corollary~\ref{cor:pr}]
Induction gives $A_j(t)\ge2^t$ and strict increase in the integer argument. Also $A_{j+1}(t)=A_j(A_{j+1}(t-1))\ge A_j(t)$ for $t\ge2$, with equality of the levels at $t=1$. Every primitive recursive function $f$ satisfies $f(x_1,\ldots,x_d)\le A_j(M)$ for some fixed $j$, where $M=\max\{5,x_1,\ldots,x_d\}$. Indeed, this holds for zero, successor and projections. Given a common index $j$ for the constituent functions, composition uses at most two iterations of $A_j$ starting at $M$. Primitive recursion uses one for the initial value and at most $M$ for the successive steps. In both cases
\[
            A_j^{\circ(M+1)}(M)\le A_{j+1}(2M+1)\le A_{j+2}(M),
\]
since $A_{j+1}(M)\ge M$ and $A_{j+2}(M-1)\ge 2^{M-1}\ge2M+1$. This proves the claim by induction.

Suppose $g$ is as in the corollary and choose its index $j$. Fix an odd $h\ge\max\{3,j+1\}$ and put $r=12(h+1)-1$. For $m\ge\max\{5,r\}$ put $s=\lceil c(h,r)\log(m/2)\rceil$. Then $2^{s-2}\ge(m/2)^{c(h,r)\log 2}/4$, which grows faster than $\log m$. Since $A_2(t)\ge2^{2^{t-1}}$ for $t\ge2$, we obtain $A_h(s-1)\ge2^{2^{s-2}}>m$ for all sufficiently large $m$. Hence
\[
           A_h(s)=A_{h-1}(A_h(s-1))>A_j(m)\ge g(r,m).
\]
With $\eps=2/m$, Theorem~\ref{thm:simplex} gives hosts above any prescribed order threshold requiring more than $n^r/m$ deletions and having labelled copy density less than $1/g(r,m)$. This is a contradiction. 
The same argument applies to the density parameter in \cite[Theorem~7.16]{DK}, irrespective of the host-order threshold, since the unlabelled count is no larger and fixing the hypergraph order at $r+1$ preserves primitive recursiveness.
\end{proof}

For the family $\F$ of $h$-cliques of $J$, the earlier weighted bound is sharp up to a constant factor in the logarithmic argument. Put $N=|\D(\F)|$ and $f_e=P_e/(BU_e)$. The chain above with the $D_e$ omitted gives $h(\F)=h$. For $0<c<1/C$ and $B$ large, take $t=\lceil c\log B\rceil$. Then $\exp(Ct)\le\exp(C)B^{Cc}\le B$. Since $0\le f_e\le\ind_{\supp P_e}$ and every point of $\supp P_e$ passes its test, \cite[Theorem~1.2]{HZ} and Proposition~\ref{prop:tests} give
\[
 \frac1{A_h(512N^4\log(2B))}
 \le\EE_U\prod_{e\in\F}f_e(X_e)
 \le U(\mathcal A)
 \le\frac1{A_h(c\log B)}.
\]

\hd{Two consequences of the graph bound}
Let $s\ge4$, $b=\binom{s}{2}$, $\eta>0$ and let $G$ be an $n$-vertex graph with $\tau_{K_s}(G)\ge\eta n^2$. A maximal family of edge-disjoint copies of $K_s$ has size at least $\eta n^2/b$, since its union meets every copy. Order each chosen copy once and take $P$ uniform on these ordered copies. Under $U$ take $s$ independent uniform vertices of $G$. Test adjacency on the $b$ pairs. Then $P_e\le (b/\eta)U_e$ on every pair by edge-disjointness, and $U(\mathcal A)=|\Emb(K_s,G)|/n^s$ since adjacency forces distinctness.

First let $r\ge3$ and $s=r+1$. Form $F$ by adding $r-2$ private vertices to each edge of $K_s$. Then $h(F)=2$. In the graph of covered pairs the original vertices form an $(r+1)$-clique and every private vertex has degree $r-1$. Thus any endomorphism permutes the original vertices and maps each private set bijectively onto the corresponding private set, so $F$ is a core. Give the private vertices constant labels. With $w=v(F)$ and $\eta=bw^r\eps$, Lemma~\ref{lem:realize} gives a host $G'$ with $\tau_F(G')/v(G')^r\ge\eta/(bw^r)=\eps$. Taking the infimum over $G$ gives
\[
 \delta_F(\eps)\le\frac{|\Aut(F)|}{w^w}\,\delta_{K_s}(bw^r\eps).
\]

Next let $s=4$, $m=r+1\ge6$ and $F=K_{r+1}^{(r)}$. The six pairs have empty total intersection. Repeat the tests to reach $m$, then apply Lemmas~\ref{lem:transfer} and~\ref{lem:realize} with $\eta=6m^r\eps$. This gives
\[
 \delta_F(\eps)\le\frac{m!}{m^m}\,\delta_{K_4}(6m^r\eps).
\]
In each case \cite[Theorem~1.2]{XZ} yields $\delta_F(\eps)^{-1}\ge A_2(c_r\log(1/\eps))$ for some $c_r>0$ and all sufficiently small $\eps$. Indeed, for $L=\log_2^* x\ge2$ in the convention of \cite{XZ} we have $x>A_2(L-1)$. Their height bound uses $\log_2(1/\eta)=\log(1/\eps)/\log 2+O_r(1)$. The factor $s!$ between unlabelled and labelled clique counts costs at most one further level for large heights, since $A_2(t+1)=2^{A_2(t)}$. Decreasing $c_r$ absorbs these constants and rounding.

\section{Increasing the size of the tests}\label{sec:lift}

Fix $2\le h\le r$ and let $J$, $V=V(J)$ and $\F$ be as in Section~\ref{sec:patterns}. A \emph{comparison} at a nonedge $uv$ of $J$ is an equality $g_u(X_u)=g_v(X_v)$ of binary words. Concatenate all comparisons at the same pair. The length of a system is the maximum length after concatenation, or zero for the empty system. All formats and lengths are fixed in advance, with padding when needed. We place no restriction on a function of a single label. For computations combining inputs from different vertices we count binary AND and unary NOT gates.

A reduction appends labels $X'_v$ with a fixed product law $U'$, extending the reference law to $U\otimes U'$. It replaces the input comparisons by new comparisons, tests and a joint condition on \emph{colours}. A colour on $S$ is a short binary word computed from the labels on $S$. A test must pass, whereas the value of a colour is left unspecified. The colour condition is a Boolean predicate on the list of colours. At each step we retain the tests and colour condition and pass only the comparisons to the next step. The product law and all functions are fixed in advance and the functions ignore subsequent labels.

We require two properties.
\begin{itemize}
\item \emph{Soundness.} For every assignment of old and new labels, the output comparisons, tests and colour condition together imply the input comparisons.
\item \emph{Cost.} For each assignment $x$ satisfying the input comparisons there is a law $\mu_x$ of $X'$ satisfying all output requirements almost surely. The cost is at most $K$ if these laws can be chosen with $(\mu_x)_e\le K U'_e$ for every $x$ as above and $e\in\F$.
\end{itemize}
We call sampling from $\mu_x$ planting the new labels. Costs multiply. Indeed, for an input law $\nu$ supported on valid assignments and prescribed labels $a,b$ on $e\in\F$,
\[
 \sum_{x:x_e=a}\nu(x)\mu_x(X'_e=b)\le K\nu_e(a)U'_e(b).
\]
The inequality still holds for unnormalised measures on countable sets if we discard any set of outcomes on the left.

\begin{lemma}[Circuit verification]\label{lem:circuit}
Consider a Boolean circuit with at most $m$ gates and at most $m$ input bits, each supplied by one vertex of $J$. One can append labels and impose comparisons of length $O(m)$ that force the circuit to accept. For every accepting input the labels can be planted at cost one so that all comparisons hold. If the inputs lie on one transversal copy of $W$, that copy suffices.
\end{lemma}

\begin{proof}
Following O'Dowd \cite[Lemmas~6 and~7]{OD}, we use the interpolation argument of Ben-Or, Goldwasser and Wigderson \cite{BGW} as in Wang \cite[\S4.3]{Wang}. First suppose all inputs lie at three pairwise nonadjacent vertices. Let $\alpha_1,\alpha_2,\alpha_3$ be the nonzero elements of $\mathbb F_4$. Represent a wire value $b$ by $p(\alpha_i)$ at vertex $i$, where $p(z)=b+az$. For an input, its supplier chooses $a$ uniformly and sends the corresponding evaluations to the other two vertices. Compare each sent message with the copy recorded by its recipient.

For NOT replace $p$ by $1+p$. For AND let $\lambda_i$ be the interpolation weights at zero for polynomials of degree at most two. Given wires $p,q$, vertex $i$ distributes the evaluations of $p_i(z)=\lambda_i p(\alpha_i)q(\alpha_i)+a_i z$ with a fresh independent uniform slope $a_i$. Again compare each sent message with the copy recorded by its recipient. Each recipient adds its evaluations. This represents the linear polynomial $\sum_i p_i$ with constant term $\sum_i\lambda_i p(\alpha_i)q(\alpha_i)=p(0)q(0)$. For the output wire $p$, compare the three values $(p(\alpha_i)-1)/\alpha_i$. They agree exactly when $p(0)=1$.

Only private slopes and incoming messages from other vertices are recorded. All outgoing messages and a vertex's own evaluations are computed locally. Conditional on the calculation before each distribution, every incoming message at a fixed vertex uses a distinct fresh slope with nonzero coefficient. These messages and the vertex's own fresh slopes are therefore independent uniform. Each $e\in\F$ contains at most one of the three vertices, giving cost one. Each input or gate contributes $O(1)$ comparison bits.

Choose one representative in each $C_i$, using the prescribed transversal if there is one. The representatives indexed by $N_W(i)$ form an independent triple sharing two vertices with the triple indexed by $N_W(i+3)$. Since $3$ generates $\Z/8\Z$, successive increments by three give a chain of eight triples covering all representatives. First consider inputs supplied by representatives. Start each input bit $b$ at a triple containing its supplier and carry it to the last triple. Across each overlap put $R,R\oplus b$ at its two vertices for a fresh fair bit $R$, independently for each bit and link. In each triple use the preceding calculation to check that the incoming and outgoing bits agree, starting with the supplied bit. Evaluate the desired circuit at the last triple. Plant the shares first, then plant the triple calculations independently conditional on all the shares. Each $e\in\F$ contains at most one vertex from each overlap and each triple.

For a bit $b$ supplied by a nonrepresentative vertex $x\in C_i$, take the representatives of $C_{i+2}$ and $C_{i+5}$. Together with $x$ they form an independent triple, since none of $2,5,3$ is congruent to $\pm1$ or $4$ modulo eight. Give the two representatives the shares $R,R\oplus b$ for a fresh fair bit $R$. Use the triple to check that their sum modulo two equals the bit at $x$. Each representative supplies its own share as a separate input to the circuit, which adds the two bits modulo two to recover $b$. Both extensions preserve cost one and add $O(1)$ comparison bits per input.
\end{proof}

\begin{lemma}[Reading a common word]\label{lem:read}
Let $u_i\in S_i\subseteq V$ for $1\le i\le\ell$, where $\ell\ge2$ and the $u_i$ are distinct. Suppose no $e\in\F$ contains all the $u_i$. Let $b_i=b_i(X_{S_i})$ be binary words of length $m\ge1$. One can append labels and construct a circuit with $O_\ell(m^2)$ gates and $O_\ell(m^2)$ input bits supplied at single vertices, together with a joint condition on one colour of $O_\ell(1)$ bits per reader. Reader $u_i$ computes its colour on $S_i$. Whenever $b_1=\cdots=b_\ell=b$, the following hold.
\begin{itemize}
\item At cost one the labels can be planted so that the circuit accepts with output $b$ and the colour condition holds.
\item For every assignment of the new labels, acceptance and the colour condition force the output to be $b$.
\end{itemize}
\end{lemma}

\begin{proof}
We combine a variant of O'Dowd's readings \cite[Lemmas~8 and~9]{OD} with the modular inner-product test of Xie and Zhu \cite[\S4.7]{XZ}. Put $d=1024m$. Choose a systematic encoding $z:\{0,1\}^m\to\{-1,1\}^d$ with $|\ip{z(b)}{z(b')}|\le d/4$ for $b\ne b'$. To see existence, keep the $m$ message signs and append the signs of $d-m$ independent random binary linear forms. The inner product depends only on the binary difference of the words. For each nonzero difference the last $d-m$ terms are independent fair signs. The probability that some difference violates the bound is at most $2^{m+1}\exp(-(d/4-m)^2/(2d))<1$. The first $m$ signs give the message. To check membership, recompute the remaining $d-m$ linear forms from this message and compare their signs with the corresponding entries. This takes $O(dm)$ gates.

At $u_i$ add a vector $G_i$ in $(\Z/(2d)\Z)^d$. Under the reference law the vectors are independent and uniform. Plant them uniformly subject to $\sum_iG_i=z(b)$. Every proper subcollection has its reference law, so the cost is one. The circuit takes $O_\ell(d\log d)$ input bits, adds the vectors modulo $2d$ and checks that every resulting coordinate is $1$ or $-1$ modulo $2d$. It then checks the resulting sign vector for membership and outputs the decoded word $b^*$. Thus acceptance implies $\sum_i G_i=z(b^*)$ modulo $2d$. The total number of gates is $O_\ell(d\log d+dm)=O_\ell(m^2)$.

Write $[a]_{2d}$ for the least nonnegative residue and $\|x\|_{\mathbb R/\Z}$ for distance to the nearest integer. For $L=32\ell$ use the following colours and joint condition
\[
 c_i=\left\lfloor\frac{L[\ip{G_i}{z(b_i)}]_{2d}}{2d}\right\rfloor,
 \qquad
 \left\|\frac1L\sum_{i=1}^{\ell}c_i-\frac12\right\|_{\mathbb R/\Z}
       \le\frac1{16}.
\]
If the circuit accepts and $b_i=b$ for all $i$, the sum before rounding is $\ip{z(b^*)}{z(b)}/(2d)$ modulo one. It equals $1/2$ for $b^*=b$ and lies within $1/8$ of zero otherwise. Rounding changes the sum by at most $\ell/L=1/32$. The two distances from $1/2$ are therefore at most $1/32$ and at least $11/32$, respectively. Whenever we use these decoders in a larger circuit, acceptance requires every decoder to accept.
\end{proof}

We now increase the size of the tests. The key point is that the number of colour bits at each level is independent of $k$.

\begin{lemma}[Reduction at level $j$]\label{lem:rank}
For $2\le j\le h$ there are positive integers $a_j,b_j$ such that, for each sufficiently large integer $k$, comparisons of length at most $A_{j-1}(k)$ can be replaced at cost at most $\exp(1/k)$ by
\begin{itemize}
\item comparisons of length at most $k^{a_j}$,
\item tests on cliques of $J$ of size at most $j$, and
\item a joint condition on at most $b_j$ colour bits on such cliques.
\end{itemize}
\end{lemma}

We defer the case $j=2$ of Lemma~\ref{lem:rank} to Section~\ref{sec:base}. Here we give the induction step and then deduce Proposition~\ref{prop:tests}.

\begin{proof}[Induction from $j$ to $j+1$]
Suppose $2\le j<h$. Write $f=A_{j-1}$ and $a=a_j$. For large integers $x$ we have $f(x^2)\ge f(x)^{2a}$. For $f=A_1$ this follows from $x^2\ge2ax$. Otherwise $f(x^2)\ge f(x+1)\ge2^{f(x)}\ge f(x)^{2a}$.

Put $x_0=k^2$ and $x_i=f(x_{i-1})$ for $1\le i\le k$. Apply level $j$ in the order $i=k,\ldots,1$, with parameter $x_{i-1}^2$ at step $i$. Write $m_i$ for the length entering this step and $m_0$ for the final length. Initially $m_k\le A_j(k)=f^{\circ k}(1)\le x_k$. By downward induction the input allowance and the output bound at step $i$ are
\[
 m_i\le x_i^{2a}\le f(x_{i-1}^2),\qquad
 m_{i-1}\le(x_{i-1}^2)^a=x_{i-1}^{2a}.
\]
All parameters are at least $k^4$, so the level-$j$ hypothesis applies throughout for large $k$. Thus $m_0\le k^{4a}$ and the logarithm of the cost is at most $\sum_{i=1}^k x_{i-1}^{-2}\le k^{-3}$.

Retain all tests. The $k$ colour conditions involve at most $kb_j$ bits in total. Group the bits by their nonempty supporting cliques $S$, assigning any constant bit to a singleton and omitting empty groups. Concatenate each group into a word $b_S$. Since $S$ lies in a clique of size $2p\ge h+1$, choose an $(h+1)$-clique $T\supseteq S$. For $u\in T$ read $b_S$ on $S\cup\{u\}$. These sets have size at most $j+1$, and the readings agree for every assignment since $b_S$ depends only on $X_S$. No $e\in\F$ contains $T$. Lemma~\ref{lem:read} therefore applies at cost one. There are at most $\sum_{i=1}^j\binom{|V|}{i}$ words and $h+1$ readers per word, so the number of new colour bits is bounded independently of $k$.

Use one circuit to decode the words and check the $k$ old conditions on their bits. By Lemma~\ref{lem:read} the decoders use $O_{J,h}(k^2)$ gates and input bits in total. Each condition has at most $b_j$ inputs and hence a bounded-size truth table. Apply Lemma~\ref{lem:circuit} to the combined circuit. Append the resulting comparisons to those of length $m_0$ and conjoin the new colour conditions. Increasing $a_{j+1}$ absorbs $k^{4a}$ and the additional polynomial length. The cost is at most $\exp(k^{-3})\le\exp(1/k)$.

For soundness the appended comparisons force acceptance. The new colour conditions force the decoded words to equal $b_S$, so all old conditions hold. Together with the retained tests and the final comparisons they imply the original comparisons by reversing the $k$ steps. In the planting all old conditions already hold. Lemmas~\ref{lem:circuit} and~\ref{lem:read} apply at cost one, without conditioning on any old colour.
\end{proof}

\begin{proof}[Proof of Proposition~\ref{prop:tests}]
Choose a nonedge $uv$ of $J$, giving all other vertices constant initial labels. Under $U$ give its ends independent uniform words of length $A_h(t)$. Under $P$ give them the same uniform word. Since no $e\in\F$ contains both vertices, $P_e=U_e$ initially.

Compare the two words. Use the preceding length calculation with $j=h$, $k=t$ and $x_0$ now a constant large enough for both the growth inequality and the level-$h$ hypothesis at $x_0^2$. Stop after the $t$ reductions, without reading the accumulated colours. The final length is at most $x_0^{2a_h}$. Since $x_{i+1}\ge2x_i$, the logarithm of the cost is at most $\sum_{i=0}^{t-1}x_i^{-2}\le4/(3x_0^2)$.

Let $Z$ consist of the colours and both words of each remaining comparison. There are only $16p^2$ nonedges of $J$, so $Z$ has at most $tb_h+O(1)$ bits. Choose a most likely value $z$ and condition the planted law alone on $Z=z$. For every $e\in\F$ and $a\in\Omega_e$,
\[
 P(X_e=a\mid Z=z)\le\frac{P_e(a)}{P(Z=z)}
 \le \exp(4/(3x_0^2))\,2^{tb_h+O(1)}U_e(a)
 \le \exp(Ct)U_e(a).
\]
Require each component of $Z$ to have its prescribed value by a test on its own support. As $z$ occurs in the planting, these values satisfy all the colour conditions and terminal equalities.

Place each test on a containing $h$-clique and combine tests on the same clique by conjunction. All tests pass under the conditioned law, which we take as the final $P$. By soundness they force the two original words to agree, an event of probability $2^{-A_h(t)}$ under $U$.
\end{proof}

\section{The graph reduction}\label{sec:base}

We prove Lemma~\ref{lem:rank} for $j=2$, adapting O'Dowd's construction \cite[\S\S3--6]{OD}. For each nonedge of $J$ choose a transversal copy of $W$ containing its ends, one vertex from each class. Use separate labels and independent plantings for the $16p^2$ choices, even when the same transversal is chosen twice. On each copy start with the chosen comparison and put identical zero words on the remaining nonedges. Each $e\in\F$ meets the transversal in at most one vertex or an edge of $W$. It suffices to obtain cost $1+O(k^{-2})$ on one transversal, with polynomial output length and a bounded number of colour bits.

We recall two identities from \cite{OD} for a sufficiently large odd prime $q$. The first expresses a sum of squares as a sum of functions on edges. The second lets us estimate a scalar product that bounds the number of coordinates nonzero modulo $q$. We check all exceptional terms in these estimates together at the end.

\hd{A sum of squares on paths}
We choose $q$ below. Use representatives in $\{0,\ldots,q-1\}$. Suppose the ends $u,w$ of a nonedge hold symbols $x,x'$ respectively. Give each participating vertex $v$ a fresh symbol $z_v$. We use the following properties of a fixed list of integral linear forms in these symbols \cite[Lemma~3]{OD}.
\begin{itemize}
\item The list contains $x-x'$. The sum of squares over the integers is a sum of boundedly many edge functions, each of size $O(q^2)$.
\item For $x=x'$ one can make all forms vanish modulo $q$ with the $z_v$ pairwise independent and uniform. Each edge term then has mean $\alpha+\beta x^2$ for constants independent of $x$.
\end{itemize}

By symmetry it suffices to consider two nonedges. Use the paths
\[
\begin{array}{c|ccc}
uw & P_1&P_2&P_3\\ \hline
02 &012&0432&0762\\
03 &043&073&0123
\end{array}
\]
oriented from $u$ to $w$. For differences $d_i$ and lengths $\ell_i>0$ with $L=\sum_i\ell_i$, put
\[
 \Phi=\sum_i\frac{d_i^2}{\ell_i}-\frac{(\sum_i d_i)^2}{L}
  =\frac1L\sum_{i<j}\ell_i\ell_j
       \left(\frac{d_i}{\ell_i}-\frac{d_j}{\ell_j}\right)^2.
\]
Take each difference as the later symbol minus the earlier one. On $P_1$ add $x$ to the first successive difference of the $z_v$ and subtract $x'$ from the last, using lengths $1/2,1/2$. On $P_2$ make the opposite changes, with lengths $1/3,1/3,1/3$ or $1/3,2/3$ according to the number of edges. For $P_3=uabw$ use the sequence $u,w,b,a$ with lengths $1/2,1,1$ and unmodified differences. Denote the three expressions by $\Phi_1,\Phi_2,\Phi_3$.

Put $z=z_w-z_u$ and $\xi=x-x'$. For the three sequences the pairs $(L,\sum_i d_i)$ are $(1,z+\xi)$, $(1,z-\xi)$ and $(5/2,z_a-z_u)$, respectively. The first summand of $\Phi_3$ is $z^2/(1/2)=2z^2$. Thus in $\Phi_1+\Phi_2+\Phi_3+2\xi^2$ the terms involving the nonedge $uw$ cancel, since
\[
       -(z+\xi)^2-(z-\xi)^2+2z^2+2\xi^2=0.
\]
The last term of $\Phi_3$ is $-2(z_a-z_u)^2/5$, supported on the edge $ua$. All remaining terms are also supported on edges. The second expression for $\Phi$ gives a positive rational combination of squares. Clear denominators in the forms and then in their weights, repeating each integral form according to its multiplicity. The term $2\xi^2$ supplies copies of $\xi$.

For $x=x'$ choose $z_u,z_w$ independently and uniformly. Make the slopes $d_i/\ell_i$ constant modulo $q$ on the three sequences, with values $z,z,2z$, respectively. The three paths are internally disjoint. On $P_3$ this sets $z_b=z_u+3z$ and $z_a=z_u+5z$ modulo $q$. The resulting symbols have the form $z_u+sz+c(x)$, with distinct coefficients $s$ from $\{0,1,1/2,1/3,2/3,3,5\}$. Take $q$ large enough to avoid all denominators and keep these coefficients distinct. Any two symbols then determine $(z_u,z)$, giving pairwise independence.

For each fixed $x=x'$, the two integer representatives at the ends of any participating edge are therefore independent and uniform on $\{0,\ldots,q-1\}$. Their difference $D_0$ has mean zero and second moment $2(q^2-1)/12=(q^2-1)/6$, independently of $x$. Thus $\EE[(D_0\pm x)^2]=(q^2-1)/6+x^2$, which gives the claimed edge means after multiplication by the fixed rational weights.

\hd{Splitting a sign}
For a vertex $v$ write $v_1,v_2,v_3$ for its three neighbours in the transversal, in a fixed order. They are pairwise nonadjacent. Following \cite[Lemmas~4 and~5]{OD}, we distribute a sign $\sigma\in\{-1,1\}$ among them. Each $v_\ell$ computes an integer $R_\ell$ and a scale $L_\ell$ from data whose law at $v_\ell$ is independent of $\sigma$.

Choose independently uniform $i,i_0$ in $\Z/3\Z$, a fair bit $\eta$ and an integer $m\ge0$ with $\Pr(m=t)=2^{-t-1}$ for $t\ge0$. Put $j=i+\eta$ modulo three, $\tau=(-1)^\eta\sigma$ and $\gamma_t=2^t-1$ for $t\ge0$. Set $w_{i_0}=\tau\gamma_{m+1}$ and $w_s=-\tau\gamma_m$ for $s\ne i_0$ in $\Z/3\Z$. With $\omega=(\tau,m,i_0)$ give the vertices the labels
\[
        X'_{v_1}=(i,\eta,w_i),\qquad X'_{v_2}=(i,\omega),\qquad X'_{v_3}=(j,\omega).
\]
For fixed $i,\eta$ the two ways to obtain $|w_i|=\gamma_t$ for $t\ge1$ are $(i_0=i,m=t-1)$ and $(i_0\ne i,m=t)$. They have probabilities $2^{-t}/3$ and $2\cdot2^{-t-1}/3$ and opposite signs. The remaining value is zero. At $v_2$ and $v_3$ the respective indices $i$ and $j$ are independent of $\eta$, so $\tau$ is fair. This proves independence of the individual laws from $\sigma$.

For an arbitrary assignment, repeated entries denote separate local copies until their agreement is verified. Each vertex uses its own copy in the formulas below. Compare $(i,w_i)$ on $v_1v_2$, $i+\eta$ with $j$ on $v_1v_3$ and $\omega$ on $v_2v_3$. For $s\in\Z/3\Z$ set $u_s=\tau-3w_s$. Since $\sum_s w_s=\tau$, the equations $c_0=0$ and $c_{s+1}-c_s=-2u_s$ are consistent cyclically. Put
\[
        R_1=3(-1)^\eta w_i,\qquad R_2=u_i-c_i,\qquad R_3=c_j.
\]
When the comparisons hold, $j=i+\eta$, so $c_j-c_i$ is zero for $\eta=0$ and $-2u_i$ for $\eta=1$. Hence $R_2+R_3=(1-2\eta)u_i=(-1)^\eta u_i$ and $R_1+R_2+R_3=(-1)^\eta(3w_i+u_i)=(-1)^\eta\tau$. In the planting this sum equals $\sigma$.

Set $L_1=1+|w_i|$ at $v_1$ and $L_\ell=2^{m_\ell+1}$ at $v_\ell$ for $\ell=2,3$, where $m_\ell$ is the local copy of $m$. Write $L_\ell=2^{s_\ell}$. Since $|w_i|=2^{s_1}-1$, a sign bit and the unary encoding of $s_1$ specify $w_i$ completely, with a fixed sign for zero. Vertex $v_2$ can reconstruct $w_i$ from $(i,\omega)$, and the exponent it obtains is at most $s_2$. With unary exponents and fixed delimiters, each entry therefore uses $O(1+s_\ell)$ bits at $v_\ell$.

Under the unrestricted law, $R_1$ is symmetric conditional on $L_1$ by the two equal probabilities above. At $v_2$ condition on $(i,m,i_0)$, and at $v_3$ on $(j,m,i_0)$. In either case $\tau$ remains a fair sign. For fixed $m,i_0$, changing the sign of $\tau$ negates every $w_s$, $u_s$ and $c_s$. Thus $R_2$ and $R_3$ are each symmetric conditional on their respective scales. Since $|R_\ell|=O(L_\ell)$ and $\Pr(L_\ell=2^s)=O(2^{-s})$, summing over dyadic scales gives, for every $T>0$ (with zero truncated terms when $T<1$),
\begin{equation}\label{eq:tails}
 \Pr(L_\ell>T)=O(1/T),\quad
 \EE[R_\ell\ind_{\{L_\ell\le T\}}]=0,\quad
 \EE[R_\ell^2\ind_{\{L_\ell\le T\}}]=O(T).
\end{equation}

\hd{Shortening the comparisons}
Let $d_0$ be the least power of two at least $k^2$. Work successively at stages $d = 2^k, 2^{k-1}, \dots, 2d_0$. At stage $d$ encode the two words at each of the sixteen nonedges by the same $q$-ary code of block length $d$, minimum Hamming distance at least $d/4$ and constant squared Euclidean norm. We verify the required size below.

Use independent path samples at each coordinate of each nonedge. Concatenate the lists of forms to obtain $Y\in\Z^D$, where $D=bd$ for an absolute integer $b$. Collecting terms by vertex gives $Y=\sum_v Y_v$, where $Y_v$ depends only on the label at $v$ even when earlier comparisons fail. For an absolute integer $B_0$ we have $\|Y_v\|_\infty,\|Y\|_\infty\le B_0q$.

Write $E=4\|Y\|^2$. For each nonedge and each term in its edge decomposition, sum over the $d$ coordinates to form a group. With matching inputs and independent path choices, the mean of a group is $4(\alpha d+\beta\sum_s x_s^2)$ for a codeword $(x_s)_{s=1}^d$. This is independent of the input by the norm condition. Write $\mu_d$ for the sum of the group means.

For matching inputs the planting makes $Y/q$ integral. Since the entries of $2Y/q$ are even and bounded by $2B_0$ in absolute value, write $2Y/q=\sum_{a=1}^{2B_0}\sigma_a$ with $\sigma_a\in\{-1,1\}^D$. At coordinate $s$ take the first $B_0+Y(s)/q$ signs positive and the rest negative. For every $v$ split the same signs among $v_1,v_2,v_3$, independently for each vertex, sign and coordinate. Write $R_{v,a,\ell}$ for the vector held by $v_\ell$ for sign index $a$.

Pass the splitting comparisons to stage $d/2$. For each $a$ and coordinate, a circuit checks that the signs $(-1)^\eta\tau$ agree across $v$. The bit $\eta$ is supplied by $v_1$ and the sign of $\tau$ by $v_2$. For $Z$ the sum of the agreed sign vectors, the circuit also requires $|Q-\mu_d|\le\Delta_d$, where $Q=q^2\|Z\|^2$ and $\Delta_d=d/100$. Apply Lemma~\ref{lem:circuit} on the transversal and pass the resulting comparisons to stage $d/2$.

Define $H=2q\sum_{v,a,\ell}\ip{Y_v}{R_{v,a,\ell}}$. Whenever the splitting and circuit comparisons hold, $\sum_{a,\ell}R_{v,a,\ell}=Z$ for every $v$. Hence $H=2q\ip{Y}{Z}$ and
\begin{equation}\label{eq:E}
                   \|2Y-qZ\|^2=E+Q-2H.
\end{equation}
In the planting $Z=2Y/q$ and $E=Q=H$.

To choose the code, observe that the circuit has $O(d)$ gates with an absolute constant independent of $q$. Each sign uses two bits. Square the bounded coordinate sums and add their squares by a balanced tree with $O(d/2^s)$ additions of $O(s+1)$ bits at height $s$. The total is $O(d\sum_{s\ge0}(s+1)2^{-s})=O(d)$. For the test on $Q$, precompute the allowed integer interval for $\|Z\|^2$ intersected with $[0,4B_0^2D]$. Its endpoints have $O(\log d)$ bits. An empty interval gives a constant rejection gate.

In each array at $v_\ell$ require the sum of its $D$ exponents to be at most $J_0D$, for a sufficiently large absolute $J_0$. Since the exponents reconstructed at $v_2$ do not exceed its own, fixed padding and unique parsing bound the splitting comparisons by $O(d)$ bits. Test the format locally. Thus for an absolute integer $a_0\ge1$ the length passed to stage $d/2$ is at most $a_0 d$. The comparisons passed from stage $2d_0$ are terminal outputs.

The initial words have length at most $2^k$, and the preceding stage $2d$, when present, passes at most $2a_0d$ bits. Thus it suffices to encode $2a_0d$ bits at stage $d$. A Hamming ball of radius less than $d/4$ has at most $2^d q^{d/4}$ words, and there are at most $1+dq^2$ squared norms. Greedy packing followed by taking the largest norm class gives at least $q^{3d/4}/(2^d(1+dq^2))$ codewords. Fix $J_0$ and hence $a_0$, then take $q$ sufficiently large with $q^{3/4}>2^{2a_0+1}$. For large $k$ the bound is at least $2^{2a_0d}$ at every stage. Encoding is local.

\hd{The exceptional entries}
At stage $d$ put $T_d=d/k^4$. Write $L_{v,a,\ell}(s)$ for the scale of $R_{v,a,\ell}(s)$. In each scalar product in $H$ retain the summands with $L_{v,a,\ell}(s)\le T_d$ to obtain $H_{\le}$, and put $H_{>}=H-H_{\le}$. Let $M_0$ bound both the number of groups in $E$ and the number of scalar products in $H$. Require each group to differ from its mean by at most $\Delta_d/M_0$ and each truncated scalar product, including the factor $2q$, to have absolute value at most $\Delta_d/M_0$. These edge tests give the first two bounds below, since $v$ is adjacent to $v_\ell$. A single final circuit checks the third bound at all stages.
\begin{equation}\label{eq:checks}
 |E-\mu_d|\le\Delta_d,\qquad |H_{\le}|\le\Delta_d,\qquad
                         |H_{>}-\mu_d|\le2\Delta_d.
\end{equation}

Fix $v,a$ and suppress these indices. Use a superscript $(d)$ for the stage. For $\ell=1,2,3$ let $\mathcal L_\ell$ be the ordered list of all $(d,s)$ with $1\le s\le bd$ and $L_\ell^{(d)}(s)>T_d$, in a fixed order across all stages. Vertex $v_2$ also computes a list $\widehat{\mathcal L}_1$ using its reconstruction of $L_1$. Impose the local bounds $4k+4$ on each exponent and $k^7$ on the size of each list, including the reconstructed list.

Each holder computes its own list and coefficients locally before the readings. For $\widehat{\mathcal L}_1$ the contribution of $v_2$ consists only of the size and addresses. The coefficients $R_1$ come from $v_1$. The final circuit checks $\mathcal L_1=\widehat{\mathcal L}_1$ and $\mathcal L_2=\mathcal L_3$ using the two separately supplied versions in each pair. For a list $\mathcal L$ held at $v_\ell$, the labels on $vv_\ell$ determine the word $(Y_v^{(d)}(s))_{(d,s)\in\mathcal L}$, padded to a fixed positive length even for an empty list. Apply Lemma~\ref{lem:read} with readers $v_1,v_2$ on $vv_1,vv_2$ for the first pair and $v_2,v_3$ on $vv_2,vv_3$ for the second. No $e\in\F$ contains both readers of a pair. These two applications per $v,a$ cover all stages, so the number of colour bits is bounded.

The circuit decodes both words, using the first for $\ell=1$ and the second for $\ell=2,3$. It uses the supplied coefficients $R_{v,a,\ell}^{(d)}(s)$ to compute $H_{>}$ separately for each $d$ and checks the last bound in \eqref{eq:checks}.

Since $|Y_v^{(d)}(s)|\le B_0q$, each of the $k^7$ slots in a padded word uses $O_q(1)$ bits. Thus the word has length $O_q(k^7)$ and its decoder uses $O_q(k^{14})$ gates by Lemma~\ref{lem:read}. The addresses and coefficients are supplied separately. Each address uses $O(k)$ bits since $s\le bd$ and $d\le2^k$. The exponent bound $4k+4$ gives $|R_{v,a,\ell}^{(d)}(s)|=O(2^{4k+4})$, so each coefficient also uses $O(k)$ bits.

The rational weights in the path identity and the second moment $(q^2-1)/6$ give a fixed common denominator for the group means. There are boundedly many groups and the squared codeword norm is $O_q(d)$, so the numerator of $\mu_d$ is $O_q(d)$. Thus $\mu_d$ uses $O_q(k)$ bits. With at most $k$ stages and $k^7$ entries per list, the remaining additions, multiplications and comparisons use polynomially many gates in $k$. Apply Lemma~\ref{lem:circuit} to turn the final circuit into output comparisons.

\hd{Soundness}
Suppose all output requirements hold. The output comparisons force the final circuit to accept, so both pairs of lists agree. In each pair the same addresses and the same label at $v$ give identical words. By Lemma~\ref{lem:read} and the colour conditions, the decoded entries are the actual $Y_v^{(d)}(s)$. Thus \eqref{eq:checks} holds before we use any comparisons passed between stages.

Now take $d=2d_0,4d_0,\ldots,2^k$ in this order. The comparisons passed to stage $d/2$ hold first by the terminal comparisons and subsequently by induction. Hence $|Q-\mu_d|\le\Delta_d$ and \eqref{eq:E} applies. Since $H\ge\mu_d-3\Delta_d$, we obtain
\[
 \|2Y-qZ\|^2\le 2(\mu_d+\Delta_d)-2(\mu_d-3\Delta_d)
                       =8\Delta_d<d/4.
\]
As $q$ is odd, each coordinate of $Y$ nonzero modulo $q$ contributes at least one to this squared norm. Two distinct input words would give at least $d/4$ such coordinates from the forms $x-x'$ by the code distance. Thus the inputs at stage $d$ agree, establishing the induction step.

\hd{Probability of success}
Fix arbitrary matching initial words. The sampling procedure depends only on these words, so they need not arise from an assignment of the old labels. At each stage reached, sample all the paths and then all the splittings with their unrestricted laws. Check the local bounds on exponents and cumulative lists, the group tests in $E$ and the tests on the truncated scalar products. Stop on failure. Otherwise $E=Q=H$ and the first two bounds in \eqref{eq:checks} imply $|Q-\mu_d|\le\Delta_d$ and $|H_{>}-\mu_d|\le2\Delta_d$. Plant the circuit for the signs and $Q$. This gives matching inputs at the next stage.

We first estimate the failure probabilities within a single stage $d$, conditional on any history reaching it. We sum the resulting bounds over the stages.
\begin{itemize}
\item The exponents in any one array are independent and each is bounded by the corresponding $m+1$, with $\EE\exp(\theta(m+1))=\exp(\theta)/(2-\exp(\theta))$ for $0<\theta<\log 2$. By the exponential Markov inequality, for $J_0$ large the sum exceeds $J_0D$ with probability $\exp(-\Omega(D))$. Over all stages the probability is $\exp(-\Omega(k^2))$. An individual exponent exceeds $4k+4$ somewhere with probability $O(2^k2^{-4k})$.
\item Each group in $E$ has variance $O_q(d)$ by independence across coordinates. Chebyshev's inequality gives total failure probability $O_q(\sum_d 1/d)=O_q(k^{-2})$ since $\sum_d1/d<1/d_0$.
\item Condition further on the paths, which fix $Y_v$ and the prescribed signs. For one truncated scalar product suppress the indices $v,a,\ell$ on $R,L$. Its mean is zero by \eqref{eq:tails}. Independence across coordinates gives variance
\[
 (2q)^2\sum_{s=1}^D Y_v(s)^2
        \EE\big[R(s)^2\ind_{\{L(s)\le T_d\}}\big]=O_q(dT_d).
\]
The failure probability is $O_q(T_d/d)=O_q(k^{-4})$ per stage and $O_q(k^{-3})$ in total.
\end{itemize}
For any one list, including a reconstructed list, let $N_d$ count its new entries at stage $d$. Count the entire batch on the first overflow and set $N_d=0$ at unreached stages. Write $\mathcal H_d$ for the history before stage $d$ and $\mathcal R_d$ for the event that it is reached. By \eqref{eq:tails},
\[
 \EE[N_d\mid\mathcal H_d]\le C\ind_{\mathcal R_d}D/T_d\le Cb k^4,\qquad
 \Pr\Bigl(\sum_d N_d>k^7\Bigr)
 \le k^{-7}\sum_d\EE N_d=O(k^{-2}).
\]
The second estimate uses total expectation over at most $k$ stages and Markov's inequality. If $T_d<1$, even the entire batch has $D=bd\le bk^4$ entries. There are boundedly many groups and scalar products at each stage, and boundedly many lists in total. Thus for every matching initial input the probability of success is at least $1-C_q/k^2$.

\hd{The marginal bound}
Fix $e\in\F$. Take as one block all the new symbols of one path construction, all the data of one sign splitting or all the new labels of one circuit calculation. For each block $i$ take the product $U^{(i)}$ of its individual vertex laws, keeping the joint law of the data at each vertex. These laws do not depend on the initial input or the previous blocks. Write $U^*=\bigotimes_i U^{(i)}$.

By induction, every surviving history enters each reached stage with matching input words, since the initial words match and each surviving stage plants matching inputs for the next. Given a surviving history $x$ before block $i$, the unrestricted law $\mu_x$ of the new labels $X'$ satisfies $(\mu_x)_e=U^{(i)}_e$. This follows from pairwise independence for the paths, from $|e\cap\{v_1,v_2,v_3\}|\le1$ for a splitting, and from Lemma~\ref{lem:circuit} for a circuit. In the last case the labels consist of shares, slopes and received messages. Outgoing messages are computed locally.

Let $\nu_i$ be the unnormalised law of histories surviving through block $i$, starting with unit mass on the fixed input. 
Discard samples failing the checks above. The cost inequality of Section~\ref{sec:lift} gives, for labels $a$ from earlier blocks and $b$ from block $i$ on $e$,
\[
 (\nu_i)_e(a,b)=\sum_{x:x_e=a}\nu_{i-1}(x)
       \mu_x(X'_e=b,\ \text{survive})
 \le(\nu_{i-1})_e(a)U^{(i)}_e(b).
\]
Thus the final unnormalised marginal on the new labels is at most $U^*_e$. Conditioning once on success costs at most $(1-C_q/k^2)^{-1}$.

For each $v$ let $\mathcal B_v$ be the set of local labels satisfying the bounds on individual exponents, exponent sums and list sizes at $v$, including reconstructed lists. These conditions use only the splitting data at $v$. Since $v$ belongs to some $e\in\F$, the marginal bound and positive success probability imply $U^*_v(\mathcal B_v)>0$.

The exponent bound makes $\mathcal B_v$ finite. In a splitting, each $w_i$ at $v_1$ allows at most two values of $m$, while $m$ is recorded at $v_2$ and $v_3$. Thus each individual label in a splitting has rational mass. The path and circuit labels also have rational masses. Consequently each $U_v^*$-atom in $\mathcal B_v$ has rational mass, being a finite product of such masses. Their finite sum $U_v^*(\mathcal B_v)$ is rational, so all masses of $U_v^*(\,\cdot\mid\mathcal B_v)$ are rational as well.

Use $U'=\bigotimes_v U_v^*(\,\cdot\mid\mathcal B_v)$ on the retained supports. For a retained tuple $b$ we have $U'_e(b)=U^*_e(b)\prod_{v\in e}U_v^*(\mathcal B_v)^{-1}\ge U^*_e(b)$. Thus the restriction incurs no further cost. The final readings and circuit have cost one, since both pairs of lists agree in the planting and \eqref{eq:checks} holds.

For all $16p^2$ choices together the logarithm of the cost is at most $-16p^2\log(1-C_q/k^2)\le32p^2C_q/k^2\le1/k$ for large $k$. The terminal comparisons have length $O(d_0)=O(k^2)$, the final circuits add polynomial length and only boundedly many colour bits remain. All tests and colours use at most an edge of $J$. This proves the case $j=2$ of Lemma~\ref{lem:rank} and completes the proof of Proposition~\ref{prop:tests}, hence of Theorems~\ref{thm:simplex} and~\ref{thm:main}.

\section*{Declaration on the use of AI}
The authors used generative AI tools to assist in discussing proof strategies, checking proofs, and improving exposition.

\end{document}